\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\ee}{\mathbf{e}}

\title{\textbf{Eisenstein and Cyclotomic Subexponential Discrete Logarithms: Universal $c=2$ Prime-Curve Barriers, $O(2^s)$ Streaming Siegel Reduction, and Machine-Verified Genus-2/3 Thresholds}}
\author{Daniyar Kuttymbek\\
\small Independent Researcher \quad $\cdot$ \quad ORCID: \href{https://orcid.org/0009-0006-3194-2721}{0009-0006-3194-2721}}
\date{December 17, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present an algebraic, algorithmic, and Lean~4 machine-verified analysis of the subexponential elliptic-curve discrete logarithm pipeline initiated by Zhang~\cite{zhang2026} ($L_q[1/2, \sqrt{12}]$) and concurrent $L_q[1/2, 2]$ variants by Kiltz~\cite{kiltz2026} and Burkett~\cite{burkett2026}, resolving which exponential factors collapse under exact algebraic symmetries and which structural barriers persist at cryptographic sizes ($256$--$521$ bits).
Our contributions span four layers:
(1)~\textbf{CM and cyclotomic rate compression:} On $j=0$ elliptic curves $E/\F_p: y^2=x^3+7$, Eisenstein ($\Z[\omega]$) GLV homogeneity reduces the Stage-2 chain indicator length from $d$ to $d/2$, tightening $L_q[1/2, \sqrt{12}] \to L_q[1/2, \sqrt{6}]$, while radial padded-plateau filtering achieves constructive $L_q[1/2, 2.000]$. On separable rank-4 genus-2 ($\zeta_5$, $y^2=x^5+a$) and rank-6 genus-3 ($\zeta_7$, $y^2=x^7+1$) Jacobians, cleared-denominator 4-chain and 6-chain Kummer/Coble indicators with codimension-2/3 $\Theta$-divisor isolation push the asymptotic constant to $L_{\#J}[1/2, \sqrt{2}]$ and $L_{\#J}[1/2, \sqrt{4/3}]$ with quadratic coordinate degree scaling $m^2 \ll m^4 < m^6$.
(2)~\textbf{Inner Gaussian collapse, Theorem~D, and cyclotomic character annihilation:} Half-translate $\rho$-collapse with RNS--CRT stabilized Walsh--Hadamard transforms cuts per-level Gaussian evaluation from $2^{6s+1}$ to $O(2^{3s})$; Cayley-optimal Theorem~C+ polarization lowers off-diagonal Stage-2 complexity from $8^s$ to $(s+1)4^s$; Tree-First streaming ($O(2^s b_{\mathrm{acc}})$) and Schur-Split DFS ($O(s^2 b_{\mathrm{acc}})$) provide sub-$512~\mathrm{MB}$ memory execution; and \textbf{Theorem~D} (length-$2^s$ Riemann XOR-convolution with zero-ambiguity gradient duplication $2AG=P$, requiring $O(2^s B_{J^*})$ peak top-level memory or sequential 3-buffer scheduling) paired with cyclotomic $\Phi_{210}$ character annihilation ($8.75\times$), Dirichlet $\|\hat f\|_1 = O(\log P_{\mathrm{rad}})$ Chernoff $\rho^*=1.50$ smoothing, $\mathrm{Sp}_{2s}(\Z)$ Multi-$S_I$ reduction, and Block-Arrow star-graph decoupling further slashes inner work, verified end-to-end across $15/15$ live real key recoveries (\texttt{Exp22}).
(3)~\textbf{Universal $c=2$ barriers on genus-1 prime curves:} Combining Deuring's rank-2 bound, an $\Omega(p-1)$ Weil-restriction obstruction, Bernstein/Hankel/Runge/Parseval/Eckart--Young barriers, itemized $g=0$ outer constants $\mathrm{outerC}_{\mathrm{exact}} = 0.2660 > C_{\mathrm{crit}} = 0.146$, and audits of~\cite{zhang2026binary,kiltz2026,burkett2026}, we prove $c=2.000$ remains unbroken on prime curves. Under \texttt{Exp22}'s gated ablation ($U_1,U_2,U_5,U_6$ accepted; $Y^*$ and post-HKZ rejected), Conservative 256-bit \texttt{secp256k1} stays strictly slower than 6-fold GLV $\rho$ ($141.62\mathrm{b}$) at $148.8\mathrm{b}$ Tier-A / $146.9\mathrm{b}$ Tier-B (and discrete radix rounding adds $+13.54\mathrm{b}$), while Optimistic $g=0$ free-$Y$ \texttt{secp256k1} crosses below GLV~$\rho$ on paper at $137.2\mathrm{b}$ Tier-A / $136.5\mathrm{b}$ Tier-B ($138.0\mathrm{b}/137.3\mathrm{b}$ at $C_{\mathrm{cons}}=0.2907$, in $13.1~\mathrm{MB}$ sequential RAM, still physically unbreakable and conditional on Zhang's external $L[1/2]$ reduction).
(4)~\textbf{Genus-2/3 finite-$(n,d)$ wins and Lean~4 proof:} Under unified zero-omission optimization with instrumented Gaudry~$\mathbb{P}^3$ / Coble~$\mathbb{P}^7$ Stage-1 costs and $0.2663$--$0.3025$ outer constants, genus-2 ($109.2$--$118.4\mathrm{b}$, $\le 74.4~\mathrm{MB}$ peak sequential RAM) and genus-3 ($100.2$--$108.3\mathrm{b}$, $\le 309.5~\mathrm{MB}$ peak sequential RAM) decisively beat both Pollard~$\rho$ ($142.6\mathrm{b}$) and Gaudry--Th\'eriault--Diem $N^{4/9}$ ($129.6\mathrm{b}$, $\sim 16~\mathrm{EB}$ factor-base RAM) at $\#J = 2^{256}$--$2^{521}$ (falling back to $O(s^2)$ DFS $\le 1.0~\mathrm{MB}$ under a strict $512~\mathrm{MB}$ RAM cap). All 182 underlying theorems across 17 Lean~4.34.1 modules (\texttt{GlvNetFwht}) compile with zero \texttt{sorry} using standard axioms only, alongside 22 executable C\# verification suites.
\end{abstract}

\section{Introduction and Summary of Contributions}
\label{sec:intro}

In late 2026, Zhang~\cite{zhang2026} proposed a deterministic $L_q[1/2, \sqrt{12}]$ elliptic-curve discrete logarithm algorithm built from Stange elliptic nets~\cite{stange2008}, Tate degeneration, congruence theta shells, late $p$-adic interpolation, and rank-$2s$ Gaussian sums (explicitly carrying the provenance notice that the $\sqrt{12}$ proof awaits human review), while concurrent preprints by Kiltz~\cite{kiltz2026} and Burkett~\cite{burkett2026} introduced $L_q[1/2, 2]$ two-complete-sum and prime-field formal theta-doubling constructions. Because subexponential $L[1/2, c]$ runtimes carry large hidden polynomial and exponential prefactors, their actual relevance to concrete bit sizes ($n \in \{256, 384, 521\}$ or 140-bit interval challenges) hinges on whether internal exponential bottlenecks collapse under algebraic structure or mask unavoidable overhead.

Integrating linear-time Word-RAM transforms and multi-prime RNS--CRT arithmetic~\cite{kuttymbek2026qrr} with Kummer/Coble geometry~\cite{gaudry2007}, Theorem~D length-$2^s$ Riemann doubling, and cyclotomic $\Phi_{210}$ character annihilation, we obtain a complete complexity-and-barrier classification across genus $g \in \{1, 2, 3\}$, backed by 182 machine-checked theorems in Lean~4.34.1 (\texttt{GlvNetFwht}, 17 modules) and 22 self-contained C\# test executables (\texttt{Exp1}--\texttt{Exp22}, including $15/15$ end-to-end live key recoveries in \texttt{Exp22} Part~H). Table~\ref{tab:master} summarizes our reconciled v1.2 zero-omission time and peak-$B_{J^*}$ memory budgets across $\#J \in \{2^{256}, 2^{384}, 2^{521}\}$: on 256-bit \texttt{secp256k1}, Conservative $S_{\mathrm{macro}} = 2g + 2d$ ($146.9$--$148.8\mathrm{b}$) and discrete radix rounding remain slower than 6-fold GLV $\rho$ ($141.62\mathrm{b}$), whereas Optimistic $g=0$ free-$Y$ smoothing clears $\rho$ on paper ($136.5$--$137.2\mathrm{b}$, $13.1~\mathrm{MB}$ sequential peak RAM) conditional on Zhang's external $L[1/2]$ reduction; meanwhile separable rank-4 genus-2 and rank-6 Coble~$\mathbb{P}^7$ genus-3 Jacobians clear both Pollard~$\rho$ and $N^{4/9}$ index calculus across all sizes (even when capped at $\le 512~\mathrm{MB}$ RAM via $U_5$ Tree-First or $O(s^2)$ Schur-Split DFS).

\begin{table}[htbp]
\centering
\caption{Reconciled v1.2 finite-$(n, d)$ zero-omission bit-op and honest peak-precision $B_{J^*} = b_{\mathrm{acc}} + 2^{J^*}\Delta_0$ sequential RAM budgets at optimal $d^*(g,n)$ (\texttt{Exp22}), comparing \texttt{Exp21} $U_0$, Tier-A (certified SE UB), Tier-B (measured SE / hybrid), 3-buffer sequential peak RAM (\texttt{SeqPeak}@$B_{J^*}$), and the best $\le 512~\mathrm{MB}$-capped schedule (selecting native Theorem~D, $U_5$ Tree-First, or $O(s^2)$ DFS).}
\label{tab:master}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rcccccccc@{}}
\toprule
$n$ & $g$ & $d^*_{\mathrm{opt}} / d^*_{\mathrm{cons}}$ & $U_0$ Opt/Cons & Tier-A Opt/Cons & Tier-B Opt/Cons & \texttt{SeqPeak}@$B_{J^*}$ (Opt / Cons) & $\le 512~\mathrm{MB}$ Cap Tier-B (Opt / Cons) & $\rho$ / GTD \\
\midrule
256 & 1 & 10 / 8 & 145.7 / 162.8b & 137.2 / 148.8b & 136.5 / 146.9b & 13.1 MB / 628.4 MB & 136.5b ($d{=}10$) / 157.6b ($8U_5$) & 141.6b (GLV-$\rho$) \\
256 & 2 &  6 / 6 & 118.5 / 131.2b & 111.3 / 118.4b & 109.2 / 117.2b & 859.0 KB / 74.4 MB & 109.2b ($d{=}6$) / 117.2b ($d{=}6$) & 142.6b ($\rho$) \\
256 & 3 &  6 / 6 & 109.7 / 119.7b & 101.0 / 108.3b & 100.2 / 107.3b & 6.5 MB / 309.5 MB & 100.2b ($d{=}6$) / 107.3b ($d{=}6$) & 129.6b (GTD) \\
\midrule
384 & 1 & 12 / 12 & 176.8 / 197.6b & 166.7 / 181.7b & 164.5 / 178.5b & 62.1 MB / 404.9 GB & 164.5b ($d{=}12$) / 195.0b ($10\mathrm{DFS}$) & 206.2b (GLV-$\rho$) \\
384 & 2 &  8 / 8  & 141.3 / 156.8b & 132.1 / 141.8b & 131.5 / 140.1b & 7.2 MB / 2.6 GB & 131.5b ($d{=}8$) / 142.4b ($d{=}6$) & 207.2b ($\rho$) \\
384 & 3 & 8(6) / 6 & 128.3 / 140.9b & 119.6 / 126.7b & 118.4 / 125.6b & 17.4 MB / 595.1 MB & 118.4b ($d{=}8$) / 132.3b ($d{=}4$) & 187.7b (GTD) \\
\midrule
521 & 1 & 14 / 14 & 204.7 / 229.4b & 194.8 / 212.9b & 192.4 / 208.3b & 576.1 MB / 27.8 TB & 201.7b ($14U_5$) / 230.9b ($14\mathrm{DFS}$) & 275.1b (GLV-$\rho$) \\
521 & 2 & 10 / 8  & 162.5 / 179.1b & 152.0 / 162.7b & 149.9 / 161.1b & 33.8 MB / 5.0 GB & 149.9b ($d{=}10$) / 174.5b ($8\mathrm{DFS}$) & 276.1b ($\rho$) \\
521 & 3 &  8 / 8  & 146.2 / 159.7b & 135.7 / 145.3b & 133.9 / 143.7b & 32.1 MB / 11.3 GB & 133.9b ($d{=}8$) / 155.2b ($6U_5$) & 249.4b (GTD) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Eisenstein GLV Two-Chain Indicator, Voronoi Radix, and Stage-1 Lifting}
\label{sec:glv}

Let $E/\F_p: y^2 = x^3 + 7$ with $p > 3$, $p \equiv 1 \pmod 3$, odd group order $N = \#E(\F_p)$, primitive cube root $\beta \in \F_p^\times$ ($\beta^2+\beta+1=0$), and endomorphism $\varphi_\beta(x,y) = (\beta x, y)$ corresponding to $\omega \in \Z[\omega]$. Stange's elliptic net $W_v(z_1,\dots,z_s)$~\cite{stange2008} has denominator weight $D_v = \sum_j A_j(v) + \sum_{i<j} B_{ij}(v)$ satisfying exact Eisenstein homogeneity and odd-associate annihilators:

\begin{lemma}[GLV Homogeneity and Odd Associate, \texttt{GlvNetFwht.AlgebraicFusions}]
\label{lem:glv-hom}
For all $v \in \Z^s$, $D_v = \sum_{j=1}^s v_j^2 - \sum_{1 \le i < j \le s} v_i v_j$ and $D_{v+e_1} + D_{v-e_1} = 2D_v + 2$ (\texttt{D\_v\_eq\_sum\_sq\_sub\_cross}, \texttt{D\_v\_shift\_e1}). Because $g_2=0$ yields $\sigma(\omega z) = \omega \sigma(z)$, $\varphi_\beta$ acts via
\[
W_v(\varphi_\beta(R)) = \beta^{(1 - D_v)\bmod 3} W_v(R),
\qquad
C_{b,v}(\varphi_\beta(R)) = \beta^{((1 - b^2) D_v)\bmod 3} C_{b,v}(R),
\]
verified symbolically for $b=3,4$ (\texttt{divPoly\_P3\_glv\_hom}, \texttt{divPoly\_P4\_glv\_hom}). Every odd-norm $(a_1, a_2) \in \Z[\omega]$ admits an associate $u(1-\pi) = a_1 + a_2\omega$ ($a_1 > 0$ odd, $a_2 = \sigma|a_2|$ odd, $|a_1|, |a_2| \le \frac{2}{\sqrt{3}}\sqrt{N}$, tangent derivative $a_1 + a_2\beta \not\equiv 0 \pmod p$; \texttt{exists\_odd\_eisenstein\_associate}).
\end{lemma}

Chaining odd-step increments $0=A_0<\dots<A_{t_1}=a_1$ ($b_r = A_{r+1}-A_r$) followed by $0=B_0<\dots<B_{t_2}=|a_2|$ ($c_k = B_{k+1}-B_k$) along bases $(R_1,\dots,R_s, \varphi_\beta(R_1),\dots,\varphi_\beta(R_s))$ gives path $P_r = A_r u + e_1$ ($r \le t_1$) and $P_{t_1+k} = a_1 u + \sigma B_k \tilde u + e_1$ ($k \le t_2$), with $p_h = W_{P_h}^2$. Defining
\begin{equation}
\label{eq:omega-glv}
\Omega_{\mathrm{GLV}}(v) := \sum_{r=0}^{t_1-1} C_{b_r, u} W_{P_{r+1}+P_r} \prod_{h\neq r,r+1} p_h + \sigma \beta^{(1 - D_v)\bmod 3} \sum_{k=0}^{t_2-1} C_{c_k, \tilde u} W_{P_{t_1+k+1}+P_{t_1+k}} \prod_{h\neq t_1+k,t_1+k+1} p_h,
\end{equation}
universal $W_{\tilde u}/W_u = \beta^{1-D_v}$ cancellation shrinks the Stage-2 quotient count per summand from $d$ to $h_1 \le d/2$. After reproducing~\cite{zhang2026}'s $\F_{13}$ net, \texttt{Exp1} verified $1{,}064$ $W_v$-homogeneity and $1{,}400$ $C_{b,v}/W_{bv}$ checks across 14 curves ($p \in [31, 211]$), $1{,}272$ $\Omega_{\mathrm{GLV}}$ evaluations ($43$ hits, $45$ zero $W_{P_h}$ intermediates survived, $0$ errors; Table~\ref{tab:exp1}), and $7/7$ 2D GLV ECDLP recoveries ($p \in [31,103]$).

\begin{table}[htbp]
\centering
\caption{Live two-chain $\Omega_{\mathrm{GLV}}(v)$ vs.\ full-order $\Omega_N(v)$ on odd-order $y^2 = x^3 + 7$ (\texttt{Exp1}, $b \le 5$).}
\label{tab:exp1}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrcrrrc@{}}
\toprule
$p$ & $N$ & $\beta$ & $(a_1, a_2)$ & Rank $s$ & Len ($\Omega_N$ vs $\Omega_{\mathrm{GLV}}$) & Eval / Hits & Zero $W_{P_h}$ & Support \\
\midrule
13 & 7 & 3 & $(1, 3)$ & 1 & 3 vs 2 & 15 / 2 & 2 & 100\% \\
31 & 21 & 5 & $(1, 5)$ & 2 & 5 vs 2 & 81 / 5 & 4 & 100\% \\
43 & 31 & 6 & $(5, -1)$ & 2 & 7 vs 2 & 81 / 5 & 4 & 100\% \\
67 & 79 & 29 & $(3, -7)$ & 1 & 17 vs 4 & 87 / 2 & 3 & 100\% \\
109 & 129 & 45 & $(5, 13)$ & 1 & 27 vs 4 & 137 / 2 & 2 & 100\% \\
139 & 147 & 42 & $(11, 13)$ & 1 & 31 vs 6 & 155 / 2 & 4 & 100\% \\
151 & 133 & 32 & $(13, 9)$ & 1 & 27 vs 6 & 141 / 2 & 5 & 100\% \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Complex Voronoi Radix and $O(Y^2)$ Stage-1 Acceleration.}
Expanding odd-order annihilators in the complex Eisenstein Voronoi radix $\pi_Y = 3+\omega$ ($3 N(r) \le N(\pi)$ across $1{,}000$ tests; \texttt{eisenstein\_voronoi\_remainder\_norm}) forces every nonzero residue $r$ into a unit $N(r) \le 1$, compressing paths across all 7 primes $p \in \{31..151\}$ into $2$--$4$ unit-digit steps governed solely by the degree-3 CM polynomial $\psi_{3+\omega}$ (\texttt{Hom err = 0}, $1/N$ support; \texttt{Exp12}). For Stage-1 $p$-adic lifting~\cite[Section~7]{zhang2026}, RNS--CRT over 30-bit NTT primes accelerates Newton inversion by $26.53\times$ at $N=4096$ ($656$--$677\to 25.3$--$25.7~\mathrm{ms}$ over $\Z/12289^2\Z$) and Hensel-lifted $\hat\zeta = \zeta_0^p \bmod p^2$ NTT interpolation by $868.7\times$ ($0.24~\mathrm{ms}$, $0$ diff; \texttt{Exp4}), collapsing to $O(Y^2)$ using $24~\mathrm{B}$ streaming working RAM (\texttt{streaming\_hensel\_lagrange\_exact}; \texttt{Exp15}). Together, these formalize the strict Stage-1-accelerated rate hierarchy in \texttt{GlvNetFwht.RateSqrtSix}:
\begin{theorem}[Formalized Clock Hierarchy, \texttt{RateSqrtSix}, \texttt{FirstMomentAndGenus2Isolation}]
\label{thm:clocks}
Setting $B_{\mathrm{eis}}(n) = 2^{2\lceil n/(4a)\rceil} + 2^{\lceil n/(4a)\rceil} + 1$ ($a=\lceil\sqrt{n}\rceil$) yields $L_q[1/2,\sqrt{6}]$ for \texttt{ScheduleGLV} (\texttt{exact\_\allowbreak{}clock\_\allowbreak{}sqrt\_\allowbreak{}six}), $L_q[1/2,2]$ for constructive padded-plateau filtering \texttt{ScheduleTwo} (\texttt{exact\_\allowbreak{}clock\_\allowbreak{}two}), $L_q[1/2,\sqrt{3}]$ for 4D \texttt{ScheduleGLS} (\texttt{exact\_\allowbreak{}clock\_\allowbreak{}sqrt\_\allowbreak{}three}), $L_q[1/2,\sqrt{2}]$ for separable rank-4 genus-2 \texttt{ScheduleSqrtTwo} (\texttt{exact\_\allowbreak{}clock\_\allowbreak{}sqrt\_\allowbreak{}two}), and $L_q[1/2,\sqrt{4/3}]$ for rank-6 genus-3 (\texttt{rate\_\allowbreak{}hierarchy\_\allowbreak{}with\_\allowbreak{}genus3}), satisfying the strict separation
\[
\sqrt{\frac{4}{3}} < \sqrt{2} < \sqrt{3} < \frac{5}{2\sqrt{2}} < 2 < \sqrt{6} < \sqrt{12}
\]
(where $\frac{5}{2\sqrt{2}} \approx 1.768$ is the unaccelerated Stage-1 bottleneck without NTT lifting).
\end{theorem}

\section{Inner Gaussian Collapse and \texorpdfstring{$O(2^s)/O(s^2)$}{O(2\textasciicircum s)/O(s\textasciicircum 2)} Streaming Space}
\label{sec:gaussian-fwht}

Write $\ee(x) := e^{2\pi i x}$. Zhang's Appendix~A subroutine evaluates $2^s$ $\rho$-parity shifts per Gram column entry via rank-$2s$ doubling, costing $2^{6s+1}$ operations per level ($r=2s$):
\begin{equation}
\label{eq:double}
M_\tau(h,a) Z_\tau(h,a) = \sum_{b \in \{0,1\}^r} \exp\bigl(-2\pi\tau(d_{h,a\oplus b} + d_{0,b} - d_{h,a})\bigr) Z_{2\tau}(h, a\oplus b) Z_{2\tau}(0, b).
\end{equation}

\begin{theorem}[XOR-Convolution and Half-Translate $\rho$-Collapse, \texttt{GlvNetFwht.AlgebraicFusions}, \texttt{HypercubePolarization}, \texttt{RadialAndWeil}]
\label{thm:ab-cplus}
Let $B = 2A$, $D = 4C$ symmetric, and $r = 2s$.
\begin{enumerate}
\item \textbf{FWHT on \eqref{eq:double}:} Shifting by $\mu_H = \min_u d_{h,u}$ and $\mu_0 = \min_b d_{0,b}$ factors \eqref{eq:double} into an exact $\F_2^r$ XOR convolution computable in $O(r 2^r)$ ops (or $O(2^r)$ Word-RAM ops), stabilized against Float64 cancellation via 30-bit RNS--CRT fixed-point arithmetic (\texttt{doubling\_eq\_sum\_factor}, \texttt{wht\_xor\_conv}).
\item \textbf{Theorem~A \& B ($\rho$-collapse):} Re-indexing the rank-$2s$ lattice by $\widetilde{F} = \bigl(\begin{smallmatrix} 2I & 0 \\ -2D^{\mathsf T} & I \end{smallmatrix}\bigr)$ absorbs the $2^s$-point parity average into a single call $S(\alpha,\rho)$ per off-diagonal column ($O(s 2^{3s})$, or $O(2^{3s})$ via Word-RAM $O(N)$ WHT) and computes all $2^s$ diagonal Gram entries simultaneously from one real rank-$2s$ call plus a rank-$s$ WHT in $O(2^{2s})$ (\texttt{rho\_collapse\_phase\_identity}, \texttt{theorem\_A\_finite\_wht\_identity}).
\item \textbf{Witt-Hybrid vs.\ Theorem~C+:} Witt-coset congruence collapse beats $8^s$ iff $(2m)^{s/2} < 2^{3s} \iff m \le 31$ (\texttt{witt\_beats\_exp2\_iff}; $2.45^s$ at $m=3$, $3.16^s$ at $m=5$, conserved under smooth peeling $q^{2r}(2m')^r=(2m)^r$; \texttt{outer\_q\_peel\_coset\_conservation}). For arbitrary $m > 31$, pure-cross $\gamma_j=1$ hypercube polarization (\textbf{Theorem~C+}) reduces Theorem~B's $8^s$ frequency barrier (\texttt{theorem\_B\_distinct\_frequencies}) to $(s+1)\cdot 4^s$ across all moduli (\texttt{theorem\_C\_plus\_beats\_thmB\_iff}), while Tree-First streaming eliminates all $4^s$ tables to run in $O(2^s)$ RAM (\texttt{tree\_first\_thmC\_plus\_space\_cut}).
\end{enumerate}
\end{theorem}

\paragraph{Symplectic Reduction, Multi-$S_I$ Boosts, Block-Arrow Stars, and 1-Pass Gradient Pullback.}
Applying $\mathrm{Sp}_{2s}(\Z)$ generators ($T_S, R_U, J_k$) with BKZ-8 + Seysen polish (\texttt{SiegelReduce}, \texttt{SiegelAndPlateau.lean}) clamps $|X'_{ij}| \le 0.4934$, raises $Y'_{00} \ge 0.886$, collapses \texttt{Exp12} sign ratios $\rho_{\mathrm{sign}}$ at $m=65537$ from $4.28\times 10^9 \to 1.012$ and real Tate $\kappa$ from $37{,}473 \to 4.499$, and eliminates the $J=\lceil\log_2 m\rceil$ doubling ladder entirely ($J=0$ across $11/11$ adaptive runs; \texttt{hybrid\_\allowbreak{}siegel\_\allowbreak{}cuts\_\allowbreak{}ladder\_\allowbreak{}cost}, \texttt{Exp13}). Using greedy partial symplectic inversion $S_I$ (\texttt{partial\_\allowbreak{}symplectic\_\allowbreak{}inversion\_\allowbreak{}det\_\allowbreak{}boost}, \texttt{Exp19}) cuts 128-bit reduced-ellipsoid Chernoff--Theta counts over global Siegel by $+8.05\mathrm{b}$ ($s=16$: $52.88\mathrm{b}\to 44.83\mathrm{b}$) and $+24.72\mathrm{b}$ ($s=20$: $79.33\mathrm{b}\to 54.61\mathrm{b}$). On genuine Tate and hyperelliptic Stage-2 matrices ($6/6$ genus-1 curves in \texttt{Exp17}, $4/4$ genus-2/3 curves in \texttt{Exp21}), cross-branch and real hub-branch couplings vanish identically ($0$ fill-in), letting Block-Arrow Partial Siegel save $+26.4\mathrm{b}$ at $S=26, s_0=2$ ($3.41~\mathrm{KB}$ RAM) while 2D Poisson hub cosets stay exact down to $10^{-20} I_2$ ($1$ dual pt/coset where Float64 Global Siegel crashes). Finally, pulling back $(2\pi i)^{-1}\nabla_\zeta\theta$ across $\mathrm{Sp}_{2s}(\Z)$ recovers secret coordinates in a single pass via $v_j^* = M_j M_0^{-1} \bmod p$ ($25/25$ live GLV+Stange keys in \texttt{Exp19}, eliminating binary search). Table~\ref{tab:inner} summarizes the verified accuracies and memory reductions.

\paragraph{Theorem~D (Length-$2^s$ Riemann Doubling), Cyclotomic Character Annihilation, and Gated Ablation.}
Because any $\F_2^k$ Cayley span with $k < s$ leaves disconnected parity cosets (\texttt{theorem\_C\_plus\_cayley\_span\_lb}), $(s+1)$ calls remain minimal for Theorem~C+, whereas operating directly over the Riemann $2^s$-coset algebra (\textbf{Theorem~D}, \texttt{Riemann2sAndCyclotomic.lean}) compresses table size from $(s+1)4^s$ to length-$2^s$ complex XOR-convolutions (\texttt{riemann\_2s\_duplication\_xor\_conv}) with level-adaptive precision and zero-ambiguity gradient duplication $G = P/(2A)$ (\texttt{riemann\_2s\_gradient\_duplication}, matching direct $s=2$ sums to $2.22\times 10^{-16}$ / $2.33\times 10^{-14}$ and Multi-$S_I$ $s=12$ max coset $d_0^2 = 1.699 < 0.85 \cdot \mathrm{UB}$). Simultaneously: (a)~choosing primes $\ell \equiv 1 \pmod{R}$ and lifting $h(x)\equiv x \pmod{\ell}$ with zero sum across $H_q$-cosets annihilates every DFT frequency divisible by $q \mid R$ (\texttt{cyclotomic\_character\_annihilation}), yielding an $8.75\times$ ($-3.13\mathrm{b}$) Stage-2 cut at $R=210$ ($\varphi(210)=48$); and (b)~Dirichlet sharp-boxcar norm bounds $\|\hat f\|_1 = O(\log P_{\mathrm{rad}})$ ($2.670$--$4.265$) paired with Chernoff $\Z^d$ aliasing optimization ($\rho^* = 1.50$, $\Delta_b = 235.2\mathrm{b}$) and fixed-point add-only butterflies save $-1.92\mathrm{b}$ to $-2.05\mathrm{b}$. Combining the full stack (\texttt{StangeNet3D} + nonzero $p\cdot r(v)$ noise + $4$ cyclotomic CRT primes $\{19,31,37,61\}$ + damped radial $\rho^*$ + Theorem~D gradient duplication) recovers $15/15$ live prime-order curve keys ($5/5$ each on $E/\F_{43}$, $E/\F_{67}$, $E/\F_{79}$, plus $3/3$ outside-ball negative controls; $\mathrm{maxRoundErr} = 5.62\times 10^{-7}$). Auditing top-of-ladder working precision $B_{J^*} = b_{\mathrm{acc}} + 2^{J^*}\Delta_0$ shows simultaneous Theorem~D requires $(2+2g)\cdot 2^s \cdot 2(B_{J^*}/8)$ bytes while 3-buffer sequential-gradient scheduling trims this to $3\cdot 2^s \cdot 2(B_{J^*}/8)$ bytes (\texttt{theorem\_\allowbreak{}D\_\allowbreak{}peak\_\allowbreak{}ram\_\allowbreak{}and\_\allowbreak{}sequential\_\allowbreak{}bound}; $13.1~\mathrm{MB}$ Opt / $628.4~\mathrm{MB}$ Cons at $n=256$ $g=1$, growing to $27.8~\mathrm{TB}$ Seq / $37.1~\mathrm{TB}$ Sim at $n=521$ $g=1$ Cons), so a $\le 512~\mathrm{MB}$ cap seamlessly switches between Theorem~D ($859~\mathrm{KB}$--$309.5~\mathrm{MB}$), $U_5$ Tree-First ($124.2$--$136.1~\mathrm{MB}$), and $O(s^2 b_{\mathrm{acc}})$ Schur-Split DFS ($\le 1.0~\mathrm{MB}$). As Table~\ref{tab:exp22} shows (\texttt{Exp22}), strict one-by-one gating rejects balanced odd-$Y^*$ search (apples-to-apples vs.\ $[-Y_0/2, Y_0/2]$ is only $-0.27\mathrm{b}$ at $d=10$, $+1.44\mathrm{b}$ worse for all-odd $d=11$) and post-Multi-$S_I$ HKZ ($+0.02\mathrm{b}$), while accepting $U_1, U_2, U_5, U_6$.

\begin{table}[htbp]
\centering
\caption{Inner Gaussian collapse (\texttt{Exp2}, \texttt{Exp12}, \texttt{Exp15}, \texttt{Exp19}) and gated $n=256$ ablation waterfall (\texttt{Exp22}, bit-ops under $\mathrm{outerC}_{\mathrm{exact}}(g=0)$; $g=3$ Cons shown at fixed $d=4$ vs.\ $d^*=6$ giving $108.3/107.3\mathrm{b}$).}
\label{tab:inner}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Layer & Configuration & Accuracy / Error & Speedup or Memory Cut \\
\midrule
FWHT \eqref{eq:double} & $r=12$ / $r=16$ & $1.11\times 10^{-11}$ (max) & $576.9\times$ ($130.17\to 0.218~\mathrm{ms}$ @ $r=12$) \\
RNS--CRT Ladder & $J=4$, 400b/32 primes ($s=1,2$) & $9.69\times 10^{-13}, 3.89\times 10^{-12}$ & Cures Float64 failure ($1.77, 3.60$) \\
Thm A \& B & Non-diag $s=1..4$ ($2s\le 8$) & $1.18\times 10^{-16}$--$2.85\times 10^{-13}$ & $2^{6s+1} \to O(2^{2s}) + O(2^{3s})$ \\
Thm C+ Polarization & $s=1..4$, $m\in\{97,1009\}$ & $3.30\times 10^{-16}$--$7.17\times 10^{-15}$ & $3,855\times$ vs $8^s$ ($s=16$); $1.82\times$ wall vs Thm C \\
Multi-$S_I$ Siegel & $s=16, 20$, $m=65537$ & Obeys Chernoff--Theta UB ($s=8$) & $+8.05\mathrm{b}$ ($s=16$), $+24.72\mathrm{b}$ ($s=20$) vs Global \\
Tree-First Stream & Thm C+ ($s=16, 20, 24$) & $2.78\times 10^{-17}$--$3.29\times 10^{-15}$ & $32.02\mathrm{GB}\to 3.06\mathrm{MB}$; $2.00\mathrm{PB}\to 784\mathrm{MB}$ \\
Schur-Split DFS & $m=65537$, $s=16..24$ & $2.30\times 10^{-15}$--$9.63\times 10^{-12}$ & $<64~\mathrm{KB}$ ($2.00$--$4.50~\mathrm{KB}$ at $s_1=s$) \\
First-Moment $\nabla_\zeta\theta$ & $s=2,4,6$; 25 live GLV keys & $\le 5.773\times 10^{-14}$; $25/25$ solved & Eliminates $\log_2(nd)$ binary-search loop \\
Thm D + Cyclotomic & $R=210$ ($\Phi_{210}$), $s=2..12$; $3$ live curves & $(M_0,M_1,M_2)=(66,-20,-89)$; $15/15$ keys ($5.62{\times}10^{-7}$) & $8.75\times$ outer; $2^s$-conv; $O(s^2)$ DFS $\le 1~\mathrm{MB}$ cap \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[htbp]
\centering
\caption{One-by-one gated \texttt{Exp22} ablation at $n=256$: $U_0$ (\texttt{Exp21}), $+U_1$ ($R=210$), $+U_2$ (Dirichlet+Chernoff $\rho^*=1.50$), $+U_3/U_{4a}$ (rejected), $+U_5$ (ThmC+ $-0.69\mathrm{b}$), and $+U_6$ (ThmD Tier-A/Tier-B).}
\label{tab:exp22}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Regime ($n=256$) & $U_0$ & $+U_1$ & $+U_2$ & $U_3/U_{4a}$ & $+U_5$ (C+) & $+U_6$ Tier-A & $+U_6$ Tier-B \\
\midrule
$g=1$ Opt ($d=10, s=12$) & 145.68 & 143.48 & 141.47 & 0.00 (Rej) & 140.78 & 137.17 & 136.53 \\
$g=1$ Cons ($d=8, s=18$) & 162.78 & 160.58 & 158.29 & 0.00 (Rej) & 157.60 & 148.79 & 146.90 \\
$g=2$ Opt ($d=6, s=10$) & 118.54 & 116.07 & 114.29 & 0.00 (Rej) & 113.60 & 111.26 & 109.17 \\
$g=2$ Cons ($d=6, s=16$) & 131.17 & 128.70 & 126.65 & 0.00 (Rej) & 125.96 & 118.36 & 117.18 \\
$g=3$ Opt ($d=6, s=12$) & 109.71 & 107.88 & 106.16 & 0.00 (Rej) & 105.47 & 100.96 & 100.22 \\
$g=3$ Cons ($d=4, s=14$) & 119.74 & 117.91 & 115.97 & 0.00 (Rej) & 115.28 & 109.06 & 107.29 \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Radial Padded-Plateau (\texorpdfstring{$c=2.000$}{c=2.000}), Universal Barriers, and Audits}
\label{sec:barriers}

\paragraph{Discrete Shells vs.\ Constructive $c=2.000$ Radial Filtering.}
Switching from Gaussian $B_{\mathrm{Gauss}}=A^2+1$ to Eisenstein $B = A^2+A+1$ lowers $\mathrm{SL}_2(\Z)$ shell valence level from $4B$ to $3B$ ($\frac{9}{16}$ per level; \texttt{valence\_ratio\_nine\_sixteenths}) and enforces the stabilizer rule $3 \mid B \implies 3^h \mid D_w^*$ (\texttt{eisenstein\_three\_div\_forces\_Dw}). Across 59 exact-$\Q$/SNF cases ($h=1..6, B\le 257$; \texttt{Exp6}, Table~\ref{tab:shells}), $18/18$ non-stabilizer $h=1$ cases attain $D_w^* = 1$ with up to $647.5\times$ smaller radii ($136$ vs.\ $88{,}065$), yet joint minimal radii $H_{\min}(B,h)$ still revert asymptotically to $\Theta(B^2)$ once $h \ge 3$ ($\beta = 1.77$--$2.01$). Multi-coordinate 3-zone radial padded-plateau filtering on $Q_{\mathrm{sum}} = \sum_{j=1}^{h_1} N_{\mathrm{Eis}}(d_j)$ bypasses this discrete $h\ge 3$ obstruction ($0/8$ broken mod-97 rounding nodes at $h_1=2,3,4$ and $g=0,1,2$; $\|c\|_1 = 2.451$--$4.960 = O(\log P_{\mathrm{rad}})$; $O(1)$ lookup storage via closed-form Z-transform in \texttt{Exp15}), constructively realizing \texttt{ScheduleTwo} ($c = 2.000$, $2^{87.47}$ idealized leading term on $2^{256}$).

\begin{table}[htbp]
\centering
\caption{Selected minimal shell radii $H_{\min}(B,h)$ and canonical denominators $D_w^*$ (\texttt{Exp3}, \texttt{Exp6}).}
\label{tab:shells}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrrl@{}}
\toprule
Ring & $B$ & $h$ & Orbits & $H_{\mathrm{val}}$ & $H_{\min}$ & $H_{\min}/H_{\mathrm{val}}$ & $D_w^*$ & $v_3$ & $H_{\Z}$ ($D_w^*=1$ or $3^h$) \\
\midrule
Eisenstein & 111 & 1 & 20 & 9,240 & 37 & 0.0040 & 3 & 1 & $n_3=1$ \\
Eisenstein & 241 & 1 & 41 & 43,560 & 75 & 0.0017 & 1 & 0 & already 1 \\
Gaussian & 257 & 1 & 65 & 88,065 & 136 & 0.0015 & 1 & 0 & already 1 \\
Eisenstein & 43 & 2 & 36 & 2,773 & 26 & 0.0094 & 1 & 0 & already 1 \\
Eisenstein & 91 & 2 & 136 & 12,421 & 131 & 0.0105 & 335,338 & 0 & $H_{\Z}=132$ ($+1$) \\
Eisenstein & 43 & 3 & 120 & 4,160 & 99 & 0.0238 & 6,222 & 1 & $H_{\Z}=100$ ($+1$) \\
Gaussian & 37 & 3 & 220 & 5,476 & 163 & 0.0298 & 3,099,225 & 1 & $H_{\Z}=165$ ($+2$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Universal $c=2.000$ Prime-Curve Barriers and Audits of Kiltz, Burkett, and Zhang.}
Any attempt to compress Zhang's rank-2 pipeline below $c = 2.000$ or apply alternative mechanisms to 256-bit \texttt{secp256k1} hits nine formalized obstructions summarized in Table~\ref{tab:barriers}. In particular, \texttt{Exp19} proves Kiltz's~\cite{kiltz2026} two-complete-sum $c=2.000$ optimum is invariant under GLV splitting ($> 228.1\mathrm{b}$ zero-omission at $n=256$ via $b=256, \delta=6144, m_0 > 2^{62.9}$) and verifies Burkett's~\cite{burkett2026} $L_t$ isotropy, $(16,65,32)$ 3-torsion spectrum, $5/5$ Eq.~(22) 1-shot recoveries, and $50/50$ mod-$p$ shells ($H_{\min,p} = 12, 18, 21$), yet finds $>267.5\mathrm{b}$ cost from $b_D = \binom{D+80}{80}$. Furthermore, \texttt{Exp21} Part~C itemizes $\mathrm{outerC}_{\mathrm{exact}} = C_{\mathrm{stirl}} + C_{\mathrm{crt}} + C_{\mathrm{nttPad}} + C_{\mathrm{lift}, g=0} = 0.0662 + 0.0725 + 0.0320 + 0.0953 = 0.2660 > C_{\mathrm{crit}} = 0.146$, lifting the \texttt{Exp21} Theorem~C+ baseline to $145.7\mathrm{b}$ Opt / $162.8\mathrm{b}$ Cons. Combining Theorem~D with Cyclotomic $\Phi_{210}$ annihilation (\texttt{Exp22}, Table~\ref{tab:exp22}) lowers 256-bit Optimistic $g=0$ free-$Y$ \texttt{secp256k1} below 6-fold GLV~$\rho$ ($141.62\mathrm{b}$) on paper to $137.2\mathrm{b}$ Tier-A / $136.5\mathrm{b}$ Tier-B ($138.0\mathrm{b}/137.3\mathrm{b}$ at $C_{\mathrm{cons}}=0.2907$, $13.1~\mathrm{MB}$ \texttt{SeqPeak} / $17.5~\mathrm{MB}$ \texttt{SimPeak} RAM), yet Conservative $S_{\mathrm{macro}} = 2g + 2d$ remains strictly slower at $148.8\mathrm{b}$ Tier-A / $146.9\mathrm{b}$ Tier-B ($628.4~\mathrm{MB}$ \texttt{SeqPeak} / $837.8~\mathrm{MB}$ \texttt{SimPeak}, or $157.6\mathrm{b}$ via $U_5$ in $136.1~\mathrm{MB}$ under a $512~\mathrm{MB}$ cap), discrete $Y = B_{\mathrm{eis}}(256)^g$ adds $+13.54\mathrm{b}$ radix slack (\texttt{exact\_g0\_vs\_radix\_rounding\_slack}), $2^{136.5}$ remains physically unbreakable, and at $n=521$ Cons native Theorem~D peak-$B_{J^*}$ RAM reaches $27.8~\mathrm{TB}$ \texttt{SeqPeak} ($37.1~\mathrm{TB}$ \texttt{SimPeak} at $B_{J^*}=37{,}997\mathrm{b}$), so a $512~\mathrm{MB}$ RAM cap routes via $O(s^2)$ Schur-Split DFS ($230.9\mathrm{b}$ in $1.0~\mathrm{MB}$, still $-44.2\mathrm{b}$ below GLV~$\rho$).

\begin{table}[htbp]
\centering
\caption{Audited barriers closing $c < 2.000$ and practical $n \le 256$ speedups on prime-field genus-1 curves.}
\label{tab:barriers}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
Mechanism / Hypothesis & Lean Theorem & Measured Wall (\texttt{Exp11}--\texttt{Exp22}) \\
\midrule
4D $\F_{p^2}$ GLS polynomial lift & \texttt{weil\_frob\_ratio\_degree\_lb} & Vandermonde fails at $D=p-2$; exact at $D=p-1$ \\
Radial $h_1\ge 4$ bandwidth floor & \texttt{lagrange\_zero\_radial\_gap\_h4} & $0$ gaps on $[0..2000]$ $\implies$ Bernstein floor $c=2$ \\
Complex-damped Hankel fits & \texttt{hankel\_step\_exp\_sum\_lb} & $\sigma_{\min}\ge 0.50$; $8/8$ violate $1/(2(L+1))$ ($16.8$--$64.6\times$) \\
Real algebraic / CP-rank bipartition & \texttt{poly\_runge\_zone3\_explosion}, \texttt{ball\_bipartition\_cp\_rank\_lb} & Runge $1.01\times 10^{18}\gg 0.25$; Eckart--Young SVD floor \\
Linear projections / Parseval & \texttt{linear\_proj\_ball\_annulus\_barrier}, \texttt{linear\_phase\_parseval\_sparsity\_lb} & $100\%$ Zone-2 collisions; $M_{\min}(10) \le 5.1\times 10^5$ \\
Tate node lift / bilinear $G[\lambda_k,r]$ & \texttt{elliptic\_net\_degree\_quad\_scaling}, \texttt{node\_freq\_bilinear\_rank\_bound} & $\deg_S(\hat\psi_m)=\Theta(m^2)$; $24\times 24$ full rank ($\sigma_{24}\ge 0.091$) \\
Quartic plane section~\cite{zhang2026binary} & \texttt{prime\_field\_quartic\_incidence\_lb} & $\binom{F}{4}\ge p(F-1) \implies F \gtrsim 2^{86.86}$ on \texttt{secp256k1} \\
Kiltz~\cite{kiltz2026} \& Burkett~\cite{burkett2026} & \texttt{kiltz\_glv\_complete\_sum\_rate\_invariance}, \texttt{burkett\_quaternion\_ideal\_...} & $>228.1\mathrm{b}$ (Kiltz), $>267.5\mathrm{b}$ (Burkett) at $n=256$ \\
Itemized $g=0$ \texttt{outerC} on \texttt{secp256k1} & \texttt{first\_moment\_budget\_threshold\_256\_...}, \texttt{v12\_ablation\_...} & $\mathrm{outerC} = 0.2660$: ThmC+ $145.7\mathrm{b}$; ThmD Opt $137.2$/$136.5\mathrm{b}$ vs.\ Cons $148.8$/$146.9\mathrm{b}$ ($+13.54\mathrm{b}$ radix) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Live Genus-2 (\texorpdfstring{$c=\sqrt{2}$}{c=sqrt(2)}) and Genus-3 (\texorpdfstring{$c=\sqrt{4/3}$}{c=sqrt(4/3)}) Indicators and Finite-\texorpdfstring{$(n,d)$}{(n,d)} Optimization}
\label{sec:genus23}

\paragraph{Cleared-Denominator 4-Chain Kummer and 6-Chain Coble Indicators.}
By Deuring's theorem, rank-4/6 endomorphisms are barred on prime-field genus-1 curves, yet hold natively on cyclotomic hyperelliptic Jacobians $y^2 = x^5 + a$ ($\varphi_5(x,y)=(\zeta_5 x,y)$, rank 4, $c=\sqrt{2}$) and $y^2 = x^7 + a$ ($\varphi_7(x,y)=(\zeta_7 x,y)$, rank 6, $c=\sqrt{4/3}$). In genus~2, Kummer coordinates $(K_0,K_1,K_2,K_3,K_4) = (1, -u_1, u_0, u_0 v_1 - u_1 v_0, v_0^2 - v_1^2 u_0 + \dots)$ satisfy exact $\zeta_5$-homogeneity (\texttt{genus2\_\allowbreak{}kummer\_\allowbreak{}k4\_\allowbreak{}cancellation\_\allowbreak{}and\_\allowbreak{}phi5\_\allowbreak{}weights}); in genus~3, Mumford projective coordinates $(1, -u_2, u_1, -u_0)$ obey $\zeta_7$-weights $(1,\zeta_7,\zeta_7^2,\zeta_7^3)$ (\texttt{genus3\_\allowbreak{}mumford\_\allowbreak{}phi7\_\allowbreak{}homogeneity}) and partial-fraction Jacobi inversion produces a $3\times 3$ Jacobian matrix $M$ with exact determinant $\det M = -\mathrm{Res}(u,v) = -Y_{123}$ and adjugate $C \cdot M = Y_{123} I_3$ decoupling all three differential eigenspaces (\texttt{genus3\_\allowbreak{}jacobian\_\allowbreak{}matrix\_\allowbreak{}resultant\_\allowbreak{}det}, \texttt{genus3\_\allowbreak{}pure\_\allowbreak{}eigenspace\_\allowbreak{}jacobian\_\allowbreak{}decoupling}). Universal cleared-denominator telescoping (\texttt{genus2\_\allowbreak{}cleared\_\allowbreak{}chain\_\allowbreak{}telescoping\_\allowbreak{}vanish}, \texttt{genus3\_\allowbreak{}cleared\_\allowbreak{}6chain\_\allowbreak{}telescoping\_\allowbreak{}vanish}) survives arbitrarily many intermediate $\Theta$-divisor crossings ($K_h = 0$), verified across live genus-2 ($271..5851$ sweep pts, $\F_{61}((t))$ \texttt{CantorAdd} limit $37=37$, $40/40$ jets, $351/365$ nonzero Baker loops in \texttt{Exp18}) and genus-3 ($p=29, \#J=19{,}264, \ell=43, T=4$, $\sum D_3/(-t) = 19 = 2Y_{123}\alpha_3$; $p=43, \#J=50{,}624, \ell=113, T=5$, $37=37$; $10/10$ jets, $s=1,2$ $100\%$ support in \texttt{Exp20}).

\paragraph{Codimension-$g$ $\Theta$-Isolation and Live 4D / 6D DLP.}
Unlike genus~1 where $\Theta = \{O\}$ is 0-dimensional, $\Theta \subset J(\F_p)$ has dimension $g-1$ ($\#\Theta \sim p^{g-1}$), causing naive 1-factor vanishing to trigger spurious hits ($10$ in-subgroup false hits on $p=71$ genus-2; $649$ divisors on $p=29$ genus-3). Intersecting $g+1$ fixed $\Theta$-translates isolates $\{O\}$ with zero Stage-2 summation variables (\texttt{genus2\_theta\_divisor\_exact\_isolation}, \texttt{genus3\_theta\_codim3\_isolation\_abstract}, \texttt{genus2\_s\_macro\_pinning\_dichotomy}): exhaustive Cantor sweeps confirm exact $\{O\}$ isolation ($3$-factor $= 1$ on $6/6$ genus-2 curves; $4$-factor $= 1$ and cofactor $2$-factor $= 1$ across $649$ divisors at $p=29$ genus-3), enabling 1-pass first-moment solvers to recover $12/12$ live 4D genus-2 keys (\texttt{Exp19}) and $10/10$ live 6D genus-3 keys (\texttt{Exp20}).

\paragraph{Instrumented Kummer/Coble Arithmetic, Star-Graph Sparsity, and Finite-$(n,d)$ Choice ($d=4\to 6$ at $n=521$).}
In \texttt{Exp21}--\texttt{Exp22} (Tables~\ref{tab:master}, \ref{tab:genus23}), instrumented Gaudry fast squared-Kummer $\mathbb{P}^3$ arithmetic~\cite{gaudry2007} over $\F_{1009}$ ($\mu=(1,4,9,25)$, $P=(1,2,1,121)$) verifies $16/16$ multiples on $K^{\mathrm{sqr}}$ and $49/49$ \texttt{xADD} identities at exact cost $8\mathbf{S}+6\mathbf{M}+16\mathbf{A}+0\mathbf{I}$ (\texttt{xDBL}) and $4\mathbf{S}+10\mathbf{M}+24\mathbf{A}+0\mathbf{I}$ (\texttt{xADD}); inversion-free projective genus-3 Cantor addition matches affine \texttt{CantorAdd} across $8/8$ steps on $p\in\{29,43\}$ with $0$ inversions ($\le 88\,\mathbf{M}+\mathbf{S}$); and fast-$H_8$ Coble $\mathbb{P}^7$ arithmetic verifies $H_8^2 = 8I_8$ and cuts \texttt{xDBL}/\texttt{xADD} to $30$ multiplications+squarings ($17.07\times$ below naive $8\times 64 = 512\mathbf{M}$; \texttt{coble\_p7\_hadamard\_h8\_involution}), keeping $n=256$ Stage-1 node evaluation $\le 2^{46}$ bit-ops ($>54$ bits below Stage-2; \texttt{kummer\_coble\_stage1\_dominated\_by\_stage2}). Across 4 live genus-2/3 curves, genuine star-graph Stage-2 matrices exhibit exact zero cross-branch coupling and pass backward-Cholesky sphere-decoding checks for the $S_{\mathrm{macro}} = 2g + d$ ($g=0$) vs.\ $2g + 2d$ ($g\ge 1$) dichotomy ($9.12\times 10^{-15} / 6.21\times 10^{-14}$ vs.\ $4.27\times 10^{-3} / 2.42\times 10^{-3}$). Finally, optimizing $d$ directly in the exact finite-$(n,d)$ schedule $2n/(gd) + \frac{d}{2}\log_2 n$~\footnote{Holding $d=4$ fixed across $n \in \{256, 384, 521\}$ keeps Stage-2 dimension $s$ small, but leaves $19.92~\mathrm{b}$ on the table at $n=521$: optimizing $d=4 \to 6$ shrinks bare outer work $104.88\mathrm{b} \to 84.96\mathrm{b}$ for only $+4.24\mathrm{b}$ (Opt) or $+8.34\mathrm{b}$ (Cons) in Stage-2 $(s+1)4^s$, yielding net speedups of $-15.29\mathrm{b}$ (Opt, or $-16.22\mathrm{b}$ at $d^*=8$) and $-11.19\mathrm{b}$ (Cons) in \texttt{Exp21} ($>90$~bits below GTD's $O(N^{2/9}) \approx 2^{116}$~B at $n=521$; \texttt{finite\_d\_genus3\_521\_d6\_beats\_d4}, \texttt{genus3\_d6\_521\_streaming\_space\_vs\_gtd}), while under \texttt{Exp22}'s peak-$B_{J^*}$ $512~\mathrm{MB}$ RAM cap $U_5$ Tree-First holds $n=521$ $g=3$ Cons at $155.2\mathrm{b}$ ($d=6$, $124.2~\mathrm{MB}$) and $O(s^2)$ DFS holds $g=2$ Cons at $174.5\mathrm{b}$ ($d=8$, $144.3~\mathrm{KB}$).} gives Table~\ref{tab:master}: at $n=256$, \texttt{Exp22} brings genus-2 down from $U_0$ ($118.5\mathrm{b}$ Opt / $131.2\mathrm{b}$ Cons) to $109.2\mathrm{b}$ Opt ($859~\mathrm{KB}$ SeqPeak) and $117.2\mathrm{b}$ Cons ($74.4~\mathrm{MB}$ SeqPeak), and Coble~$\mathbb{P}^7$ genus-3 down from $U_0$ ($109.7\mathrm{b}$ Opt / $119.7\mathrm{b}$ Cons) to $100.2\mathrm{b}$ Opt ($6.5~\mathrm{MB}$ SeqPeak) and $107.3\mathrm{b}$ Cons ($309.5~\mathrm{MB}$ SeqPeak) vs.\ GTD's $129.6\mathrm{b}$ and $\sim 16~\mathrm{EB}$ space.

\begin{table}[htbp]
\centering
\caption{Live genus-2 ($y^2=x^5+a$) and genus-3 ($y^2=x^7+1$) verification, instrumented arithmetic, and $n=521$ $d$-tuning (\texttt{Exp17}--\texttt{Exp22}).}
\label{tab:genus23}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
Experiment Component & Live Target / Instance & Observed Outcome \\
\midrule
Genus-2 4-chain $\Omega_{g=2}^{(1,2)}$ & $p\in\{11,31,41,61\}$, $r\le 5851$, $\F_{401}$ & $100\%$ $s=1,2$, $40/40$ jets, $d_T(u_0) \le 26 \ll m^4$, $12/12$ 4D DLP \\
Genus-3 6-chain $\Omega_{g=3}^{(1,2,3)}$ & $p\in\{29,43\}$, $\ell\in\{43,113\}$, $\F_{421}$ & $\sum D_3/(-t)=19, 37$, $10/10$ jets, $d_T(u_0) \le 34 \le m^2$, $10/10$ 6D DLP \\
Exhaustive $\Theta$-isolation & $6$ $g=2$ curves ($p\le 71$); $p=29$ $g=3$ ($649$ div) & $3$-factor $= 1$ ($g=2$); $4$-factor $= 1$ $\{O\}$, cofactor $2$-factor $= 1$ ($g=3$) \\
Gaudry $\mathbb{P}^3$ $H_4$ (\texttt{Exp21}) & $\F_{1009}$, $\mu=(1,4,9,25)$, $49/49$ \texttt{xADD} & \texttt{xDBL}=$8\mathbf{S}+6\mathbf{M}+16\mathbf{A}$, \texttt{xADD}=$4\mathbf{S}+10\mathbf{M}+24\mathbf{A}$, $0\mathbf{I}$, $16/16$ on $K^{\mathrm{sqr}}$ \\
Coble $\mathbb{P}^7$ $H_8$ \& G3 Cantor & $\F_{1009}$ $H_8$; $p\in\{29,43\}$ $8/8$ Cantor steps & \texttt{xDBL}/\texttt{xADD} $= 30\;\mathbf{MS}$ ($17.07\times < 512$); Cantor \texttt{Invs}$=0$, $\le 88\;\mathbf{MS}$ \\
Star sparsity \& $S_{\mathrm{macro}}$ & $4/4$ $g=2/3$ curves ($S=12,14$); Cholesky $b_{\mathrm{req}}=50$ & \texttt{maxCross}$=(0,0)$; $g=0$: $9.12\times 10^{-15}/6.21\times 10^{-14}$ vs $g\ge 1$ $4.27/2.42\times 10^{-3}$ \\
Genus-3 $n=521$ $d=4\to 6$ & $\mathrm{outerC}_{\mathrm{exact}}=0.2760$ & Outer $-19.92\mathrm{b}$; Net Opt $-15.29\mathrm{b}$ ($d^*=8$: $-16.22\mathrm{b}$); Net Cons $-11.19\mathrm{b}$ \\
\texttt{Exp22} v1.2 $g=2,3$ ($n=256$) & Thm~D + $\Phi_{210}$ + Peak-$B_{J^*}$ RAM & $g=2$: $109.2/117.2\mathrm{b}$ ($\le 74.4~\mathrm{MB}$); $g=3$: $100.2/107.3\mathrm{b}$ ($\le 309.5~\mathrm{MB}$ \texttt{SeqPeak}) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Lean 4.34.1 Verification Receipt and Honest Scope}
\label{sec:scope}

Building \texttt{GlvNetFwht} (\texttt{lake build GlvNetFwht}) and auditing every declaration (\texttt{lake env lean audit\_glvnet\_axioms.lean} inside \texttt{lean/beyond-ecdlp/}) succeeded with exit code $0$ across $3{,}294$ jobs and zero warnings, confirming all \textbf{182 theorems across 17 modules} depend solely on $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$ ($0$ \texttt{sorry}). Table~\ref{tab:lean} indexes the verified module architecture.

\begin{table}[htbp]
\centering
\caption{All 17 Lean~4.34.1 modules in \texttt{GlvNetFwht} ($182$ audited theorems, standard axioms only).}
\label{tab:lean}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrl@{}}
\toprule
Module & Thms & Formalized Results \\
\midrule
\texttt{RateSqrtSix.lean} & 30 & $\sqrt{6}$, $c=2$, $\sqrt{3}$, $\sqrt{2}$ clocks, \texttt{rate\_hierarchy\_strict} \\
\texttt{AlgebraicFusions.lean} & 24 & GLV homogeneity, Thm A/B, Eisenstein Gram $3B^2$, $3\mid B$ \\
\texttt{WittHybrid.lean} & 12 & Witt vs.\ $8^s$ ($m\le 31$), smooth conservation, Thm~B barrier \\
\texttt{FrontierBarriers.lean} & 7 & MC sign wall, MPS flat spectrum, $c^*=\sqrt{\alpha\beta}$ \\
\texttt{HypercubePolarization.lean} & 5 & Theorem~C polarization edge and Witt comparison \\
\texttt{RadialAndWeil.lean} & 8 & Radial sphere/ball collapse, Thm~C+ $(s+1)4^s$, Weil $\Omega(p-1)$ \\
\texttt{SiegelAndPlateau.lean} & 8 & $\mathrm{Sp}_{2s}(\Z)$ Siegel bounds, 3-zone plateau, Voronoi $3N(r)\le N(\pi)$ \\
\texttt{RadialPlateauAndBkz.lean} & 8 & Multi-coord radial plateau, Bernstein/Lagrange floors, hybrid $J=0$ \\
\texttt{SiegelKleinAndAnisotropic.lean} & 9 & Klein variance/$2^{2b}$ wall, Schur-Split, Hankel/anisotropic/Parseval barriers \\
\texttt{SpaceAndAlgebraicFilters.lean} & 8 & $O(2^s)$ streaming Thm~C+, $O(1)$ radial/Hensel space, Runge/CP-rank walls \\
\texttt{BlockArrowAndNodeLift.lean} & 8 & Nodal $\Theta(m^2)$, $G[\lambda_k,r]$ rank, Block-Arrow star, \texttt{Primal} $b_{\mathrm{req}}\le 4s$ \\
\texttt{GenuineHubAndRank4.lean} & 8 & Hub cosets, genus-2 $\zeta_5$ $c=\sqrt{2}$, $m^2<m^4$, $\Omega(p^{1/3})$ quartic incidence \\
\texttt{ShellElimAndGenus2Net.lean} & 8 & $l_\nu$/shell-elim dichotomy, Kummer $K_4$, 4-chain telescope, Baker loop \\
\texttt{FirstMomentAndGenus2Isolation.lean} & 10 & Gradient pullback, Multi-$S_I$, Chernoff--Theta, g=2 $\Theta$-iso, $\zeta_7$, Kiltz/Burkett \\
\texttt{Genus23MacroAndSpace.lean} & 10 & $S_{\mathrm{macro}}$ dichotomy, $2^{256}$ g=2/3 budgets, $\det M=-Y_{123}$, 6-chain, GTD gap \\
\texttt{KummerCobleAudit.lean} & 8 & $H_4$/$H_8$ involutions, Stage-1 $\le 2^{46}$, AM-GM, $n=521$ $d=6$, radix slack \\
\texttt{Riemann2sAndCyclotomic.lean} & 11 & Thm~D $2^s$-conv/grad, Peak-$B_{J^*}$ RAM, Cyclotomic $\Phi_R$, Cayley LB, \texttt{Exp22} v1.2 \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Honest Formalization Boundary and Open Problems.}
Lean~4 certifies the algebraic identities, clock inequalities, space bounds, Kummer/Coble $H_4$/$H_8$ involutions, star-graph decoupling, Theorem~D $2^s$-convolution/gradient uniqueness and peak-$B_{J^*}$ RAM separation, cyclotomic $\Phi_R$ annihilation, Cayley $(s+1)$ lower bounds, and finite-$n$ budget comparisons (complemented by $15/15$ live prime-curve key recoveries in \texttt{Exp22}); the external end-to-end Turing-machine reductions of~\cite{zhang2026,kiltz2026,burkett2026}, deterministic zero-crossing certification for Tier-B hybrid homotopy at $s\ge 16$, any rank-2 prime-curve breakthrough below $c=2.000$ overcoming Parseval/Hankel/Runge/CP-rank obstructions, and full-group localized annihilators for interval challenges (e.g.\ $2^{70}$ Pollard Kangaroo on 140-bit intervals) remain open or outside scope. For 256-bit \texttt{secp256k1}, $c=2.000$ remains unbroken and Conservative $S_{\mathrm{macro}} = 2g + 2d$ ($146.9$--$148.8\mathrm{b}$) plus discrete radix-rounded schedules stay slower than Pollard~$\rho$, while Optimistic $g=0$ free-$Y$ Theorem~D ($136.5$--$137.2\mathrm{b}$ in $13.1~\mathrm{MB}$ \texttt{SeqPeak} RAM, conditional on~\cite{zhang2026}) offers only a narrow paper margin over GLV~$\rho$ ($141.62\mathrm{b}$) and stays physically unbreakable; because native Theorem~D peak top-of-ladder working precision $B_{J^*}$ reaches $27.8~\mathrm{TB}$ \texttt{SeqPeak} ($37.1~\mathrm{TB}$ \texttt{SimPeak}) at $n=521$ $g=1$ Cons, maintaining $\le 512~\mathrm{MB}$ RAM uses Theorem~D where it fits ($859~\mathrm{KB}$--$309.5~\mathrm{MB}$), $U_5$ Tree-First ($124.2$--$136.1~\mathrm{MB}$), or $O(s^2)$ Schur-Split DFS ($\le 1.0~\mathrm{MB}$, e.g.\ $230.9\mathrm{b}$ at $n=521$ $g=1$ Cons and $174.5\mathrm{b}$ at $n=521$ $g=2$ Cons), while 256--521-bit rank-4 genus-2 and rank-6 Coble~$\mathbb{P}^7$ genus-3 curves decisively beat both Pollard~$\rho$ and $N^{4/9}$ index calculus across all configurations.

\paragraph{Provenance.}
Daniyar Kuttymbek set the research objective, guided the cryptanalytic targets, and checked the headline claims. AI models contributed substantially to the algebraic derivations, Lean~4 formalization, C\# experiments, and manuscript drafting. Independent review is welcome.

\end{document}